\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
\fi
\usepackage{booktabs,array,enumitem,microtype,needspace}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{vextenddouble}{2016}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{bracelefttp}{23A7}
  \pdfglyphtounicode{braceleftmid}{23A8}
  \pdfglyphtounicode{braceleftbt}{23A9}
  \pdfglyphtounicode{braceex}{23AA}
  \pdfglyphtounicode{ceilingleftBigg}{2308}
  \pdfglyphtounicode{ceilingrightBigg}{2309}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{unionsqdisplay}{2A06}
\fi

\usepackage{tikz}
\definecolor{deep}{RGB}{18,78,95}
\definecolor{accent}{RGB}{0,116,105}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Orbit counting and minimum-cost certificates}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Orbit Counting and Minimum-Cost Certificates for Finite Groups},
  pdfkeywords={finite groups, orbit counting, subgroup permutability, linear matroid parity, connectivity}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\lead}[1]{\par\smallskip\Needspace{3\baselineskip}\noindent{\bfseries #1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ab}{\mathrm{ab}}
\newcommand{\PP}{\#\mathrm P}
\newcommand{\FP}{\mathrm{FP}}
\newcommand{\NP}{\mathrm{NP}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\cM}{\mathcal M}
\newcommand{\cJ}{\mathcal J}
\begin{document}
\title{Orbit Counting and Minimum-Cost Certificates\\for Finite Groups}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
A fixed finite group acts diagonally on a list of transitive sets. Each observation specifies one orbit on a subset of positions. When all position types are allowed, the global orbits consistent with a record can be counted in polynomial time if every two subgroups permute. Otherwise counting is $\PP$-complete under polynomial-time Turing reductions, even for pair observations supplied with a compatible tuple. For each $m\ge2$ we construct a group with four-point types for which counting is polynomial below width $m$ and $\PP$-complete at width $m$. For groups on the tractable side of the unrestricted classification, we also determine the cost of certifying a specified orbit. Let $R_0$ be the sum of the generator ranks of the primary components of the abelianization. For an explicit menu of windows of size at most a fixed $b\ge2$, optimization is polynomial-time solvable when $(b-1)R_0\le 2$. Above this bound, budget decision is $\NP$-complete even at unit cost with a sufficient menu. For induced connectivity, arbitrarily many sets can be handled when an edge belongs to at most two sets. Three sets sharing edges can already give hardness on bipartite graphs.
\end{abstract}


\section{Two questions about local observations}\label{intro}

Suppose each position carries a bit, and a comparison tells whether two bits agree. If the answers are consistent and the comparison graph has $c$ components, they leave $2^{c-1}$ strings up to a common flip. To certify one proposed string up to that flip, a cheapest spanning tree suffices whenever the available comparisons connect the graph.

Now let each position carry any nonempty subset of three bits. Each bit can be flipped simultaneously at all positions carrying it, independently of the other bits. One comparison reports agreement for every bit shared by its endpoints. Counting still reduces to connected components, separately for each bit. Buying one comparison can connect components in several graphs at once. Finding the fewest comparisons that certify a given string becomes $\NP$-hard. This example uses just the fixed group $C_2^3$. We determine the complexity of counting for every group and of certification throughout the tractable counting class.

\subsection{Input and main results}

Fix a finite group $G$. Write $C_d$ for the cyclic group of order $d$. An input lists $n\ge 1$ labelled positions and for each position a subgroup $H_i\le G$. Its possible values form the transitive $G$-set $X_i=G/H_i$ of left cosets. Thus the single-position orbit is known. All subgroups are allowed, with repetition. On $X=\prod_{i=1}^n X_i$ the group acts by simultaneous left translation. Write $[x]=Gx$ and, for a nonempty window $U\subseteq[n]$, write $[x_U]=Gx_U$ for the orbit of the restriction. Position labels are retained throughout. A \emph{named tuple} is a specific element of $X$, so distinct tuples can describe the same orbit. All polynomial bounds refer to input bit length with $G$ fixed.

\lead{Counting} A record $\mathcal R$ lists windows $U$ with representatives $a^U\in\prod_{i\in U}X_i$. The answer on $U$ is the single orbit $[a^U]$. Overlapping representatives need not agree, even for a consistent record. Define
\begin{equation}\label{record}
 Z(\mathcal R)=\{y\in X:y_U\in [a^U]\text{ for every entry of }\mathcal R\},
 \qquad N(\mathcal R)=|Z(\mathcal R)/G|.
\end{equation}
The requested count is zero for an inconsistent record. Repeated entries and windows of unbounded size are allowed. Input size includes the full list of incidences and local values.

Two subgroups \emph{permute} if the sets $HK$ and $KH$ coincide. A group in which every pair of subgroups permutes is called \emph{quasihamiltonian}. This condition allows nonnormal subgroups.

\begin{theorem}[Counting]\label{count}
If $G$ is quasihamiltonian, $N$ belongs to $\FP$. Otherwise $N$ is $\PP$-complete under polynomial-time Turing reductions. Hardness holds on connected bipartite graphs of bounded degree with one cyclic stabilizer type on each shore, one fixed pair answer on all edges and a compatible named tuple supplied. The degree bound may depend on $G$.
\end{theorem}

\lead{Certification} The input now gives a named tuple $x\in X$, an explicit menu $\cM$ of windows of size at most a fixed $b\ge2$, and nonnegative rational costs $c_U$ in binary. A sublist $\cJ$ is a \emph{certificate for $x$} if
\begin{equation}\label{cert}
 \{y\in X:[y_U]=[x_U]\text{ for all }U\in\cJ\}=[x].
\end{equation}
We minimize $\sum_{U\in\cJ}c_U$, reporting infeasibility if necessary. Budget decision asks whether the minimum is at most a given rational bound. The menu may omit arbitrary windows. The choice may depend on $x$ and serves only to certify its orbit.

For a finite abelian group $A$ let $A_p$ be its $p$-primary component and $r_p(A)=\dim_{\F_p}(A_p/pA_p)$. Set
\begin{equation}\label{rank}
 A=G_{\ab}=G/[G,G],\qquad R_0(G)=\sum_{p\mid |G|}r_p(A).
\end{equation}
This sum counts independent prime-order quotient coordinates, including those at different primes. For instance, $C_{30}$ has a single generator and $R_0(C_{30})=3$.

\begin{theorem}[Minimum-cost certification]\label{opt}
Fix a nontrivial quasihamiltonian group $G$ and $b\ge2$. A given sublist can be tested for sufficiency in deterministic polynomial time. Moreover,
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item if $(b-1)R_0(G)\le 2$, a minimum-cost certificate can be found in deterministic polynomial time, or infeasibility detected,
\item if $(b-1)R_0(G)\ge 3$, budget decision is $\NP$-complete even when every window has size exactly $b$, every price is one, each $H_i$ contains $[G,G]$ and the full menu certifies every tuple of the given types.
\end{enumerate}
\end{theorem}

For $G=1$ the empty certificate always suffices. For any $G$ in Theorem~\ref{opt}, testing the whole menu decides feasibility by monotonicity. In (ii), all actions factor through the abelianization. A fixed choice of windows then works for one target exactly when it works for all, as translation in each coordinate commutes with the action. The optimization theorem makes no assertion about groups outside the hypothesis.

\begin{center}
\small
\begin{tabular}{@{}lcrll@{}}
\toprule
Group & Counting & $R_0$ & Pairs & Triples\\
\midrule
$C_8$ & $\FP$ & 1 & polynomial & polynomial\\
$C_6$, $C_2^2$, $Q_8$ & $\FP$ & 2 & polynomial & $\NP$-complete\\
$C_{30}$, $C_2^3$ & $\FP$ & 3 & $\NP$-complete & $\NP$-complete\\
$S_3$ & $\PP$-complete & 1 & \multicolumn{2}{c}{outside Theorem~\ref{opt}}\\
\bottomrule
\end{tabular}
\end{center}
\noindent The last two columns concern budget decision with an explicit menu. In particular, $C_8$ and $S_3$ have the same rank sum but lie on opposite sides of Theorem~\ref{count}.

\Needspace{7\baselineskip}
\subsection{Relation to earlier work}

\lead{Counting assignments and orbits} The finite-domain counting constraint satisfaction dichotomy of Bulatov and its effective formulation by Dyer and Richerby \cite{Bulatov,DR} concern counts of satisfying assignments for a fixed finite language. When all types are available, windows can be replaced by pairs with uniquely determined auxiliary values (Lemma~\ref{pair}). This gives a finite language on the disjoint union of the types, with separate unary type constraints. Burnside's lemma also calls for counts of fixed assignments. Proposition~\ref{restrict} gives the converse reduction even when only some position types are available. Theorem~\ref{count} gives a test directly on $G$, with an explicit algorithm for all fixed-point systems. For restricted types Theorem~\ref{arity} exhibits an arbitrary threshold in the window size. The hardness proofs use the graph homomorphism theorem of Dyer and Greenhill \cite{DG,DGcorr}.

\lead{Coordinates} The group structure used below is classical \cite{BCE,Block}. A subgroup-preserving bijection as in Thomas, Markin and Oggier \cite{TMO} can transport intersection indices. We use Baer's crossed isomorphism construction \cite{Baer,Schmidt} and the quaternion law in \cite{Bachiller} to track each translated coset with a multiplication law affine in each variable. These two properties let one use the same coordinates for every local representative and every fixed-point test.

\lead{Choosing observations} Sections~\ref{dual} and~\ref{alg} convert the certificate condition into a generation test and then into weighted linear matroid parity \cite{IK} or weighted matroid intersection \cite{Frank}. The distinction between counting and certification matters even for one consistent record. The index in Proposition~\ref{gen} can be nine when the orbit count is five.

\lead{Induced connectivity} For pair observations on independent factors, the selected edges must connect each prescribed vertex set internally. This is also called 1-Reach Green Bridges Placement \cite{FK} or Connectivity Network Sparsification \cite{NWS}. Fluschnik and Kellerhals \cite[Propositions 3 and 4]{FK} prove unit-cost hardness for seven sets and tractability for two. A two-color dual matroid construction appears in \cite{Hurtado}. Herkenrath et al.\ \cite[Theorem 2]{HFGK} treat edges shared by at most two sets when each set induces a cycle. Theorem~\ref{threegraphs} treats arbitrary induced graphs under the same incidence bound and proves hardness at three. The reduction uses the common star of Kone\v{c}n\'y et al.\ \cite{SMST} and shows how to force the incidences at unit cost. Section~\ref{lower} explains why simply discarding their weights would fail.

\section{One additive model for all left cosets}\label{coordsec}

We need to vary an orbit representative while holding a group element fixed, and also to vary the group element while holding a representative fixed. The following form of the classical group constructions makes both operations affine.

\begin{proposition}[Simultaneous coordinates]\label{coords}
For a finite group $G$ the following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item Every two subgroups permute.
\item There exist a finite abelian group $V$ and a bijection $\phi:G\to V$, with $\phi(1)=0$, such that for every $H\le G$ and $g\in G$,
\begin{equation}\label{left}
 V_H=\phi(H)\le V,\qquad \phi(gH)=\phi(g)+V_H.
\end{equation}
\item Such coordinates exist in which the transported group law also satisfies
\begin{equation}\label{star}
 x*y=x+y+B(x,y)
\end{equation}
for a biadditive map $B:V\times V\to V$.
\end{enumerate}
Under these conditions one can choose $V$ with $r_p(V)=r_p(G_{\ab})$ for all $p$, with one exception. If the Sylow $2$-subgroup is Hamiltonian, the equality at $p=2$ becomes $r_2(V)=r_2(G_{\ab})+1$.
\end{proposition}

\lead{Provenance} Recall that a Hamiltonian group is a nonabelian group in which every subgroup is normal. For non-Hamiltonian modular $p$-groups, Baer's crossed isomorphism \cite{Baer}, as presented in \cite[Theorem 2.5.9]{Schmidt}, already transports the subgroup lattice and right cosets. Indeed $(gH)^{-1}=Hg^{-1}$, so inversion before a right-coset correspondence gives a left-coset correspondence. We give a left-coset version using a split cover to display the correction term and its descent explicitly. For $Q_8$ we use a known brace multiplication \cite[Theorem 3.1 in the preprint]{Bachiller}. In the language of braces, \eqref{star} is a two-sided brace law and \eqref{left} says that every multiplicative subgroup is a left ideal. Indeed, associativity of $*$ gives $B(B(x,y),z)=B(x,B(y,z))$, and \eqref{left} implies $B(V,V_H)\subseteq V_H$. For the ring interpretation and the analogous left-ideal condition in Hopf--Galois theory see \cite{Rump,ST}. We include all calculations needed here.

\begin{proof}
Part (c) implies (b). Under (b), taking the union over $h\in H$ gives
\[
 \phi(HK)=V_H+V_K=V_K+V_H=\phi(KH).
\]
The bijection then gives (a). We prove (c) assuming (a).

\lead{Reduction to prime powers} Every Sylow subgroup is normal. Indeed its product with any conjugate is a $p$-subgroup, forcing equality. Thus $G$ is the direct product of its Sylow subgroups. Each subgroup splits across these factors, since taking suitable powers extracts each primary component of an element. Direct sums of the coordinate systems and their correction terms will therefore suffice.

On abelian factors take $B=0$. On each factor, products of subgroups are their joins. The identity $(AB)\cap C=A(B\cap C)$ for $A\le C$ therefore makes the subgroup lattice modular. By the classification of Iwasawa, in the form of \cite[Theorem 2.4]{BCE}, each remaining factor $P$ is either $Q_8\times E$ with $E$ elementary abelian of exponent dividing two, or has an abelian normal subgroup $L$ and a cyclic supplement $\langle t\rangle$ with
\[
 P=L\langle t\rangle,\qquad tat^{-1}=q a\quad (a\in L),\qquad
 q=1+p^s,\quad s\ge1,\quad s\ge2\ \text{if }p=2.
\]
We write $L$ additively and take the inverse of the indicated generator when needed to match our conjugation convention.

\lead{A cyclic supplement} Write $|t|=p^m$. Start with the split cover $\widetilde P=L\rtimes C_{p^m}$ with product $(a,k)(b,l)=(a+q^k b,k+l)$ and map $(a,k)\mapsto at^k$ onto $P$. The intersection $L\cap\langle t\rangle$ may be nontrivial. Put
\[
 \tau(k)=\frac{q^k-1}{q-1},\qquad
 \widetilde V=L\oplus\Z/p^m\Z,\qquad
 \widetilde\phi(a,k)=(a,\tau(k)\bmod p^m).
\]
For distinct nonnegative integers $k,l$ one has
\begin{equation}\label{valuation}
 v_p(\tau(k)-\tau(l))=v_p(k-l).
\end{equation}
In fact, for $p\nmid u$ and $e\ge1$ ($e\ge2$ at $2$), the binomial expansion gives $v_p((1+p^eu)^p-1)=e+1$. A power prime to $p$ leaves the valuation of the difference from $1$ unchanged. Apply these facts to $q^{|k-l|}-1$. Hence $\tau$ induces a permutation modulo $p^m$.

Write $x=\widetilde\phi(a,k)$ and let $u_x$ denote its last coordinate. From $\tau(k+l)=\tau(k)+q^k\tau(l)$ we get
\begin{equation}\label{scalar}
 x*y=x+q^k y=x+y+p^s u_x y .
\end{equation}
The scalar on the right is well defined. Since $q^{p^m}$ acts trivially on $L$ and $v_p(q^{p^m}-1)=s+m$, the integer $p^{s+m}$ annihilates $\widetilde V$. Thus the last term of \eqref{scalar} is biadditive.

The $j$th group power of $x$ has additive coordinate
$(1+q^k+\cdots+q^{(j-1)k})x$. For $k=0$ this is $jx$. For $k>0$ the valuation argument \eqref{valuation} with $q^k$ in place of $q$ shows that the coefficients run through every residue modulo the additive order of $x$. Hence the two cyclic subgroups generated by $x$ coincide. If $x,y$ are in the image of a subgroup, so is $q^{-k}y$, with the inverse scalar taken modulo the exponent. Multiplying $x$ by this element gives $x+y$. The image is therefore additive and $x+q^k V_H=x+V_H$ for any such image $V_H$. Conversely every additive subgroup is closed under \eqref{scalar} and is a group under $*$ by finiteness.

Let $D_0$ be the kernel of the cover. The fibers of the covering map become additive cosets of $\widetilde\phi(D_0)$. They identify $P$ as a set with $V=\widetilde V/\widetilde\phi(D_0)$. Both multiplication and addition are well defined on the fibers, so $x*y-x-y$ descends to a biadditive map. Taking inverse images of subgroups under the quotient maps proves \eqref{left} and the converse subgroup correspondence on the quotient. Thus a subset generates $P$ precisely when its image generates $V$. The minimum generating number of $P$ is $r_p(P_{\ab})$. Indeed, a subset generating the elementary quotient $P/(P^p[P,P])$ cannot lie in a maximal subgroup, since every maximal subgroup of a finite $p$-group is normal of index $p$. This proves the rank assertion in this case.

\lead{The quaternion factor} Write an element of $Q_8\times E$ uniquely as $(i^a j^b(-1)^c,e)$, with $a,b,c\in\F_2$. In the coordinates $(a,b,c,e)\in\F_2^3\oplus E$, the correction term is
\[
 B\big((a,b,c,e),(a',b',c',e')\big)=(0,0,aa'+bb'+ba',0).
\]
Here the last product in the third entry comes from commuting $j$ past $i$. If $H$ contains $z=(-1,0)$, then $H$ and its cosets are full preimages under the quotient map by $\langle z\rangle$, which just forgets the third coordinate. If $H$ omits $z$, squaring shows $H\subseteq\{1,-1\}\times E$. Multiplication on this central subgroup is addition and $B(x,h)=0$ for every $x$ and every $h$ in its image. This proves \eqref{left} even for subgroups mixing the two factors. The abelianization forgets the sign coordinate, giving the stated difference of one in rank.
\end{proof}

\begin{remark}
The quantifier in (c) is existential. Even on $C_5$, interchanging $1$ and $2$ in additive notation and fixing the other entries preserves all subgroup cosets in the sense of (b). Its transported multiplication has no biadditive correction, since any nonzero bilinear correction $\lambda xy$ on $\F_5$ would make translation by $-\lambda^{-1}$ constant, and the permutation is not additive.
\end{remark}

\section{Counting compatible orbits}\label{countsec}

We first record a reduction that preserves both named solutions and stabilizers. It is the hidden-variable encoding of a constraint \cite{BCVW} in the category of $G$-sets.

\begin{lemma}[Replacing one window by pairs]\label{pair}
For every fixed $G$, a record can be converted into pair observations with a $G$-equivariant bijection of solution sets. This uses one fresh position per entry and one pair per incidence, hence polynomial bit size. Each new pair specifies a function from the auxiliary type to an original type.
\end{lemma}
\begin{proof}
For an entry $(U,a^U)$ take $K_U=\bigcap_{i\in U}\Stab_G(a_i^U)$. Introduce a fresh position $z_U$ of type $G/K_U$ and on $(z_U,i)$ prescribe the orbit of $(K_U,a_i^U)$. This orbit is the graph of $gK_U\mapsto g a_i^U$. All images together determine $gK_U$ uniquely, by the definition of $K_U$. Each solution thus extends uniquely and equivariantly, and restriction gives the inverse.
\end{proof}

The auxiliary type depends on the supplied answer. This construction preserves a fixed record. Charging separately for the new pairs would change the optimization problem.

\subsection{Affine constraints and fixed points}

Assume $G$ quasihamiltonian. Fix the coordinates of Proposition~\ref{coords}, and use $V_i=V_{H_i}$. By \eqref{left}, the set $X_i$ identifies with $V/V_i$. For an entry $U$, lift its values to $\alpha_i^U\in V$. The possible named answers on $U$ form
\begin{equation}\label{TU}
 (\alpha_i^U+V_i)_{i\in U}+\im T_U,\qquad
 T_U(t)=\big(t+B(t,\alpha_i^U)+V_i\big)_{i\in U}.
\end{equation}
This follows by moving the representative through $G$ in \eqref{star}. The map $T_U$ is additive. For $g\in G$ put $s=\phi(g)$. A tuple with lifts $y_i$ is fixed by $g$ precisely when
\begin{equation}\label{fixed}
 s+B(s,y_i)\in V_i\qquad (1\le i\le n).
\end{equation}
These are affine conditions on the tuple. Both formulas are independent of the lifts because $B(V,V_i)\subseteq V_i$.

\begin{lemma}[Counting affine fibers]\label{affine}
Let $f:L\to M$ be a homomorphism of finite abelian groups given by a matrix on cyclic decompositions. Solvability of $f(u)=v$ and the number of solutions can be computed in polynomial bit complexity.
\end{lemma}
\begin{proof}
Write $M=\Z^d/D\Z^d$ in diagonal form, and let $F$ be the $d\times m$ matrix of lifts of the images of the $m$ source generators. The lattice $\Lambda=F\Z^m+D\Z^d$ is the inverse image of $\im f$. Test membership of a lift of $v$ in $\Lambda$ and compute $h=[\Z^d:\Lambda]$ by integer normal forms \cite{KB}. If membership holds, the count is $|L|h/|M|$, since $|\im f|=|M|/h$. The zero-dimensional cases have the same interpretation with the empty product equal to one.
\end{proof}

\lead{Algorithm} For each $g$, impose \eqref{fixed} and all conditions \eqref{TU}, using one variable in $V/V_i$ for each position and a separate $t_U\in V$ for each entry. Lifts $y_i$ do not count as additional choices. Apply Lemma~\ref{affine} to this combined system. If its solution count is $m_g$, then
\begin{equation}\label{burn}
 |Z(\mathcal R)^g|=\frac{m_g}{\prod_U|\ker T_U|},\qquad
 N(\mathcal R)=\frac{1}{|G|}\sum_{g\in G}|Z(\mathcal R)^g|.
\end{equation}
Every admissible original tuple allows exactly $|\ker T_U|$ choices for the parameter of entry $U$, independently. Fixedness here is imposed on the original positions alone. The second equality is Burnside's lemma. The group data are fixed, the matrix dimensions are polynomial in the input length, and all solution counts have polynomial bit length. This proves the positive part of Theorem~\ref{count}.

\lead{Why stabilizers matter} Let $G=C_9\rtimes C_3$ act on $\Z/9\Z$ by $a\mapsto u+4^v a$, where $v\in\Z/3\Z$. This is the cyclic-supplement case of the classification. On three positions prescribe the pair orbit of $(0,d)$ on the first two. Translating the first entry to zero leaves multiplication by $4$ on the two differences. If $3\mid d$, the first difference stays $d$ and the third entry has five orbits, three fixed residues and two orbits of length three. Otherwise the first difference can be normalized to $d$ uniquely and the third entry has nine choices. In particular, even within one record, compatible orbits can have different sizes.

\subsection{One pair relation suffices for hardness}

Choose nonpermuting cyclic subgroups $H,K$. Such a pair exists whenever (a) of Proposition~\ref{coords} fails. Indeed, if every cyclic pair permutes, then $hk\in\langle k\rangle\langle h\rangle\subseteq KH$ for all $h\in H$, $k\in K$, and the reverse inclusion follows as well. Write
\[
 P=\langle H,K\rangle,\qquad L=H\cap K.
\]
The key point in choosing cyclic subgroups is that $L$ centralizes both generators and hence lies in $Z(P)$.

Form a bipartite graph $T$ with separate shores $G/H$ and $G/K$. Two cosets are adjacent if they meet. Its edge relation is exactly $G(H,K)$, the orbit of the two identity cosets. Its components correspond to the left cosets of $P$. In fact, two edges indexed by $g,g'\in G$ share their left or right endpoint precisely when $g^{-1}g'$ lies in $H$ or $K$, respectively. Consecutive steps therefore generate exactly $P$. The component of the identity edge has shore sizes $[P:H],[P:K]$ and $[P:L]$ edges. It is complete bipartite exactly when
\[
 [P:L]=[P:H][P:K]\quad\Longleftrightarrow\quad
 |HK|=|P|\quad\Longleftrightarrow\quad HK=KH .
\]
The last equivalence uses the subgroup criterion for a product of two subgroups. Thus each component here is incomplete.

Given a connected bipartite graph $B_0$ with at least one edge and a choice of shores, use the indicated coset types and the single answer $G(H,K)$ on every edge, ordered from the $H$-side to the $K$-side. The identity cosets supply a witness. Named solutions are precisely shore-preserving homomorphisms $B_0\to T$. Each image lies in some component $gP$. Every vertex there is fixed by $gLg^{-1}$, by centrality in $P$, and every edge there has that exact stabilizer. Since the image contains an edge, we obtain
\begin{equation}\label{shore}
 \#\{\text{shore-preserving homomorphisms }B_0\to T\}
       =[G:L]\,N(\mathcal R_{B_0}).
\end{equation}
The fixed multiplier in \eqref{shore} uses both connectedness and the presence of an edge. It is specific to this reduction.

By the Dyer--Greenhill theorem \cite[Theorems 1.1 and 1.2]{DG}, with the correction in \cite{DGcorr}, counting homomorphisms to $T$ is $\PP$-complete even with some constant bound on input degree. One may equivalently use the connected component of the identity edge as target, since all components of $T$ are isomorphic. For a connected input containing an edge, a nonbipartite graph gives zero and a bipartite graph requires summing \eqref{shore} for the two orientations. An isolated vertex contributes $|V(T)|$, and counts multiply across components. The oracle calls preserve the degree bound.

Finally, for any fixed $G$, guess a tuple in a canonical encoding, check the record, and accept only if the tuple is lexicographically least among its $G$-translates. Exactly one witness per compatible orbit is accepted. This proves membership in $\PP$ and finishes Theorem~\ref{count}. For example, two distinct transposition subgroups in $S_3$ give $T$ equal to the six-cycle and the multiplier in \eqref{shore} is six.

\begin{corollary}[Degree of a pair record]\label{deg}
For every fixed group, counting pair records on graphs of maximum degree two is in $\FP$. If some subgroups do not permute, counting on connected bipartite graphs of maximum degree at most three is $\PP$-complete under polynomial-time Turing reductions if, in addition to the answer in Theorem~\ref{count}, the two same-type equality answers are allowed. The witness can still be supplied.
\end{corollary}

\begin{proof}
Conflicting answers to the same pair give zero. After merging duplicates, each component at degree at most two is a path, a cycle or a single vertex. For each $g\in G$ restrict the domains to values fixed by $g$. Along a path keep the number of extensions for each last value, adding counts from compatible preceding values. On a cycle, enumerate the starting value and check the closing edge. Multiply the component counts for that $g$ and then average over $g$. This counts fixed assignments before taking any orbit quotient.

For hardness, split a vertex of degree $d\ge1$ in the reduction of \eqref{shore} into a path of $2d-1$ copies of its type. Put the $d$ original incidences on the odd vertices, one each, and prescribe the diagonal orbit on every path edge. This is the standard use of equality to bound occurrences, as in the setting of \cite{DGJR}. Here the diagonal is a single answer by transitivity. The odd copies have the original color in the bipartition. The result is connected of degree at most three and each solution has a unique equivariant extension, preserving the supplied witness.
\end{proof}

\subsection{If only some position types are available}\label{restricted}

The negative part of Theorem~\ref{count} uses the freedom to choose $H,K$. For comparison, if every position is regular, each pair observation prescribes a relative group element. One can propagate values along a spanning forest, checking all other edges for consistency. Each window reduces to comparisons with one of its positions. With $c$ components including isolated positions the answer is zero on inconsistency and $|G|^{c-1}$ otherwise, since one initial group value per component is free. The following test handles any fixed nonempty collection of permitted types.

Let $\Omega$ be the disjoint union of the permitted types and $d=\max(2,|\Omega|)$. Let $\Gamma$ consist of the individual $G$-orbits in $\Omega^j$ for $1\le j\le d$. For $g\in G$, restrict the domain to $\Omega^g$ and every relation to that domain, obtaining $\Gamma_g$. We use \emph{strong balance} in the sense of \cite{DR}. Briefly, take a relation defined by conjunction, equality and existential quantification, and split its free coordinates into three nonempty blocks. Form a matrix indexed by values on the first two blocks whose entries count the possible third blocks. After zero rows and columns are removed, the matrix must be permutable to block diagonal form with each block of rank one, for every such relation and split.

\begin{proposition}[Restricted types]\label{restrict}
With all windows and all single-orbit answers allowed on the permitted types, orbit counting is in $\FP$ if every $\Gamma_g$ with nonempty domain is strongly balanced. Otherwise it is $\PP$-complete under polynomial-time Turing reductions. This criterion is decidable for fixed finite data.
\end{proposition}

\begin{proof}
For a record $I$ write $f_I(g)=|Z(I)^g|$. In any long window, positions having the same typed value in its representative must remain equal. Keep one occurrence of each distinct typed value and require equality to its copies by diagonal pair orbits. This expresses $f_I(g)$ as a count of assignments over $\Gamma_g$. Unary orbit constraints specify types.

Conversely, in a constraint instance over $\Gamma_g$, each nonempty relation forces a particular type on each argument. Inconsistent types or empty constraints give zero. Every nonempty restricted relation comes from a unique original orbit, since orbits are disjoint. A repeated variable forces the corresponding entries of its representative to agree, since group elements act by bijections. Check this and remove repeated arguments. For each constraint use its unrestricted orbit as a record entry. Variables absent from all constraints contribute an explicit power of $|\Omega^g|$. Thus evaluating $f_I(g)$ suffices.

For the reverse reduction to orbit counts, let $\mathcal F$ consist of the distinct nonempty fixed sets $\Omega^h$, $h\in G$. For $F\in\mathcal F$ define
\[
 K_F=\{h\in G:h\text{ fixes every point of } F\},\quad
 a_F=|\{h:\Omega^h=F\}|,\quad z_F=|Z(I)\cap F^n|.
\]
Form a record $J_F$ on fresh positions by listing every point of $F$ once in a single window of its prescribed types. Its solution set is $G/K_F$. In every orbit on $Z(I)\times G/K_F$ we can normalize the last component to $K_F$. The remaining action on the first component is by $K_F$. Burnside's lemma gives
\begin{equation}\label{tri}
 |K_F|\,N(I\sqcup J_F)
   =\sum_{h\in K_F} f_I(h)
   =\sum_{\substack{E\in\mathcal F\\ E\supseteq F}}a_E z_E .
\end{equation}
Order the sets by decreasing size. This triangular system has positive diagonal $a_F$, so one orbit query per set recovers all $z_F$. The number of queries depends only on the fixed action. Now $f_I(g)=z_{\Omega^g}$ when $\Omega^g\ne\varnothing$, and $f_I(g)=0$ otherwise since $n\ge1$. Empty instances are evaluated directly. Applying the effective counting dichotomy \cite{DR} to each nonempty domain proves the claim.
\end{proof}

\subsection{A prescribed threshold for the window size}\label{aritysec}

Lemma~\ref{pair} introduces new types. If they are unavailable, the first hard width can be arbitrarily large, even when each position has only four possible values.

\begin{theorem}[Four-point types]\label{arity}
For each fixed $m\ge2$ there is a finite group with a list of $m$ transitive sets of size four having the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item Counting is in $\FP$ whenever every window omits at least one of the types. In particular, this holds for all records of width less than $m$.
\item Using only one fixed $m$-position answer, with one position of each type, counting is $\PP$-complete under polynomial-time Turing reductions, even with a compatible tuple supplied.
\end{enumerate}
\end{theorem}

\begin{proof}
Put $r=m-1$. Over $\F_2$, write $h=(h_1,\ldots,h_r)$ and $\sigma(h)=\sum_jh_j$. Let $G$ consist of triples $(u,v,h)$ with $u,v\in\F_2$ and $h\in\F_2^r$, with multiplication
\[
 (u,v,h)(u',v',h')=(u+u',v+v',h+h'+uv'e_1).
\]
The bilinear central term gives associativity, the identity is zero, and the inverse has last entry $h+uv e_1$ with the first two entries unchanged. The $r+1$ actions on copies of $\F_2^2$ are given by
\begin{align*}
 A_j:\quad (y,z)&\longmapsto(y+v,z+h_j+\delta_{j1}uy)\qquad(1\le j\le r),\\
 C:\quad (x,t)&\longmapsto(x+u,t+\sigma(h)+vx+uv).
\end{align*}
Here $\delta_{j1}$ is one for $j=1$ and zero otherwise. The actions are transitive by varying $h$ and the first-coordinate shift. Composition in $A_1$ introduces $uv'$. In $C$, the correction beyond $\sigma(h)+\sigma(h')$ and the term linear in $x$ is $uv+u'v'+vu'$, equal to $uv'+(u+u')(v+v')$. Thus the formulas respect the stated law.

For a fixed element, the fixed-point equations on each type are affine. For a fixed representative of a window omitting $C$, all images are affine functions of the common parameters $(u,v,h)$. If $A_\ell$ is missing, replace $h_\ell$ by the free parameter $q=\sigma(h)+uv$. Given all remaining parameters, this is a bijective substitution. Every $C$ position now uses $q$ and no observed $A_j$ needs $h_\ell$. This works with repeated occurrences of a type. Hence every allowed local orbit in (i) is an affine subspace. Eliminate its local parameters by Gaussian elimination, intersect with the fixed-point equations and apply Burnside's lemma.

For (ii) prescribe the orbit of the all-zero tuple. Group the first $r$ positions into a left block with values $((y,z_1),\ldots,(y,z_r))$, and let the right position have value $(x,t)$. By the action formulas, the relation on these blocks is exactly
\begin{equation}\label{eight}
                   t=\sigma(z)+xy .
\end{equation}
Each allowed pair of blocks determines the parameters taking zero to it uniquely. Collapsing each left block to $(y,\sigma(z))$ gives the graph on two shores of four vertices defined by $t=s+xy$ for left value $(y,s)$. Its vertices have degree two. Left values with the same $s$ share a neighbor at $x=0$, and those with the same $s+y$ share one at $x=1$. These two moves connect all four left values, so the graph is a single eight-cycle. Each collapsed left value has $2^{r-1}$ lifts.

For a connected bipartite input $B$ with an edge and left shore $L$, use one left block per left vertex, one $C$ position per right vertex and one prescribed window per edge. Any edge has trivial pointwise stabilizer in a solution, so each orbit has size $|G|$. A shore-preserving homomorphism to the eight-cycle lifts independently at every left vertex. A rotation exchanges the shores of the cycle. Thus, writing $\mathcal C_8$ for that graph,
\[
 |G|N(\mathcal R_B)=2^{(r-1)|L|}\,|\Hom(B,\mathcal C_8)|/2.
\]
The all-zero tuple is a witness. Hardness follows from \cite{DG,DGcorr} by the same component argument as for \eqref{shore}. Membership follows by canonical representatives.
\end{proof}

\begin{remark}[Types of size at most three]
Either some three-point action has image $S_3$, or every transitive image is cyclic. In the first case the unequal-pair orbit on that type already gives the six-cycle reduction, with the same orbits as the image group $S_3$. In the second case the joint image embeds in a product of cyclic groups and is abelian, so all widths are tractable by Theorem~\ref{count}. Thus a delayed hardness threshold as in Theorem~\ref{arity} for $m\ge3$ requires four values unless $\FP=\PP$.
\end{remark}

\section{Which observations certify a given orbit?}\label{dual}

Assume henceforth that $G$ is quasihamiltonian. For the specified tuple $x$, take
\[
 S_i=\Stab_G(x_i),\quad W_i=V_{S_i},\quad
 P_x=\prod_i V/W_i,\qquad
 \Delta_U V=\{(t+W_i)_{i\in U}:t\in V\}.
\]
Write $\Delta V=\Delta_{[n]}V$. Changing the base point on each transitive set gives a bijection
\begin{equation}\label{origin}
 \theta_i:X_i\longrightarrow V/W_i,\qquad g x_i\longmapsto\phi(g)+W_i .
\end{equation}
Indeed $g x_i=h x_i$ if and only if $gS_i=hS_i$, so \eqref{left} suffices. Under $\theta=\prod_i\theta_i$ the target orbit becomes $\Delta V$. Agreement with the target on $U$ becomes membership of the restriction in $\Delta_U V$. For nonnormal $H_i$, using the actual stabilizer $S_i$ is essential. If $x_i=g_iH_i$, this stabilizer is $g_i H_i g_i^{-1}$.

The product map need not identify the other global orbits with cosets of $\Delta V$. We only test equality with the target. This is why certification requires just the left-coset property, whereas the algorithm for an arbitrary record also uses the affine multiplication law.

\Needspace{10\baselineskip}
\lead{The same types can need different certificates} In the nine-point action of Section~\ref{countsec}, take all three pairs at unit cost. For $x=(3,0,1)$ the two pairs through the middle position suffice. Normalize the middle value to zero. The left value must be $3$, and the right value can be normalized to $1$ by multiplication by a power of $4$ fixing $3$. A single pair always leaves the unused position ambiguous.

For $x=(1,0,2)$ any two pairs fail. Translate their common position to zero. Both differences are units, so the two other entries can independently take three values each. Simultaneous multiplication has only three choices. Even the full triangle fails for this target. Indeed $(1,0,2)$ and $(1,0,5)$ agree on every pair, since both $2,5$ and $1,4$ are related by powers of $4$. A group element fixing both $0$ and $1$ is the identity. Thus a menu feasible for one tuple can be infeasible for another with exactly the same types.

\subsection{Relations supported on a window}

Write $\widehat V=\Hom(V,\mathbb Q/\Z)$ additively, and set $B_i=W_i^\perp\le\widehat V$. These are exactly the characters of $V/W_i$ lifted to $V$. Define
\begin{equation}\label{relations}
 D=\left\{(\chi_i)\in\bigoplus_i B_i:\sum_i\chi_i=0\right\},
 \qquad D_U=\{\chi\in D:\chi_i=0\text{ for }i\notin U\}.
\end{equation}
A relation in $D$ tests a tuple by summing the character values at its entries. This sum vanishes on a simultaneous translation of the target.

\begin{proposition}[Generation criterion]\label{gen}
For any sublist $\cJ\subseteq\cM$, the number of named tuples agreeing with $x$ on $\cJ$, divided by $|[x]|$, equals
\begin{equation}\label{index}
 \left[D:\sum_{U\in\cJ} D_U\right].
\end{equation}
In particular, $\cJ$ certifies $x$ if and only if the indicated subgroups generate $D$.
\end{proposition}
\begin{proof}
In $P_x$, the annihilator of $\Delta V$ is $D$. The inverse image of $\Delta_U V$ under projection to $U$ has annihilator $D_U$, since all outside coordinates are free. For finite abelian groups, the annihilator of an intersection is the sum of the annihilators. This follows by dualizing the sum identity $(A+B)^\perp=A^\perp\cap B^\perp$ and using $A^{\perp\perp}=A$. The double-annihilator identity follows from the natural inclusion and $|A^\perp|=|P_x|/|A|$, by counting characters of $P_x/A$ via cyclic decomposition. Thus the intersection has size $|P_x|/|\sum D_U|$, while $|[x]|=|P_x|/|D|$. It always contains the target.
\end{proof}

The index in \eqref{index} counts additive classes relative to $x$. In the $C_9\rtimes C_3$ example with $d=0$, it equals $9$ for $x=(0,0,0)$ and the observed pair, although the record has only five global orbits.

\subsection{The rank contributed by one window}

For each prime dividing $|V|$, put
\[
 E_p=D_p/pD_p,\qquad
 L_{U,p}=\im\big((D_U)_p\longrightarrow E_p\big).
\]
Here a subscript $p$ on a group takes its primary component. Generation in Proposition~\ref{gen} is equivalent to
\begin{equation}\label{span}
 \sum_{U\in\cJ} L_{U,p}=E_p\qquad\text{for every }p.
\end{equation}
Indeed, if the images span, the quotient of $D_p$ by the chosen subgroups satisfies $Q=pQ$. Iteration gives $Q=0$, since a power of $p$ kills $Q$. The converse follows by projection.

\begin{lemma}[Local rank bound]\label{bound}
For every window,
\begin{equation}\label{local}
 \dim L_{U,p}\le (|U|-1)r_p(V).
\end{equation}
Bases of the spaces $E_p$ and matrices for the subspaces $L_{U,p}$ are computable in polynomial time.
\end{lemma}
\begin{proof}
For a finite abelian $p$-group $F$, the dimensions of $F/pF$ and $F[p]=\{z:pz=0\}$ coincide by cyclic decomposition. The image $L_{U,p}$ is a quotient of $(D_U)_p/p(D_U)_p$. Deleting one entry embeds the $p$-torsion subgroup of $(D_U)_p$ into $|U|-1$ copies of $\widehat V[p]$, because the deleted character is the negative sum of the others. Each copy has dimension $r_p(V)$.

For clarity, present $\bigoplus_i(B_i)_p$ by cyclic generators with diagonal relation lattice $\Lambda_0\subseteq\Z^m$. Lift the sum map to a matrix $F$ into a cyclic presentation $\Z^a/\Lambda_1$ of $\widehat V_p$. A basis of $\Lambda=\{v:Fv\in\Lambda_1\}$ is obtained from the integer kernel of $[F\ -D_1]$ by projection onto the first $m$ coordinates, where $D_1$ is a basis matrix of $\Lambda_1$. This projection is injective on the kernel because $D_1$ has independent columns. Now $D_p=\Lambda/\Lambda_0$ and $E_p=\Lambda/(\Lambda_0+p\Lambda)$. In a basis of $\Lambda$, reduction of $\Lambda_0$ modulo $p$ and ordinary elimination give the desired quotient coordinates. Repeat the kernel calculation on the generators at $U$ and pad with zeros outside $U$ to obtain the local images. All these operations have polynomial bit complexity by \cite{KB}.
\end{proof}

\lead{Where to reduce modulo $p$} The reduction must take place inside $D_p$. For example, take $\widehat V=C_4^2$ with $B_1=\langle(1,0)\rangle$ and $B_2=\langle(1,2)\rangle$. Their intersection has order two. The only nonzero relation is $((2,0),(2,0))$. It survives in $D/2D$ but vanishes after reducing separately in both $B_i/2B_i$. That incorrect reduction would discard the only useful pair.

\section{Optimization below the threshold}\label{alg}

We first work with the additive rank $\sum_p r_p(V)$. The extra rank of the quaternion group will be handled separately. By \eqref{span}, feasibility is tested by taking all columns supplied by the menu. Assume these columns span each required space. The retained cost equals the total menu cost minus the cost deleted. We therefore maximize the latter while retaining all spans.

\subsection{One prime with at most two columns per window}

Suppose only one prime is present and $(b-1)r_p(V)\le2$. Choose a basis of each $L_{U,p}$, padding with zero columns to give exactly two labelled columns per window. Keep repeated columns with distinct labels. Let $M$ be the column matroid of the resulting matrix, with ground set $E$. For a set $S$ of deleted columns, the dual rank formula gives
\begin{equation}\label{dualrank}
 r_{M^*}(S)=|S|-r_M(E)+r_M(E\setminus S).
\end{equation}
Consequently $E\setminus S$ spans if and only if $S$ is independent in $M^*$. A matrix whose rows form a basis of the nullspace of the original matrix represents $M^*$ over the same field. A certificate corresponds to deleting an independent union of complete pairs, with reward $c_U$ for deleting both columns of $U$.

\begin{lemma}[Pair deletion]\label{parity}
A maximum-reward independent union of pairs in this representation can be found in deterministic polynomial time.
\end{lemma}
\begin{proof}
We spell out the reduction to the minimum-weight parity basis problem to allow odd dual rank and optimal deletions of nonmaximum cardinality. Embed the representation into the smallest even dimension $d$ at least its rank, adding a zero row if necessary. At rank zero only the empty deletion is independent. Otherwise for each $i<j$ add a new pair consisting of copies of the standard vectors $e_i,e_j$. Every independent union of old pairs can be completed to a basis with standard vectors. Their number is even, so arbitrary pairing of the added vectors uses available new pairs. Conversely the old pairs in such a basis are independent.

There are only $\binom{d}{2}$ new pairs. Give an old pair weight $C-c_U$ and each new pair weight $C$, where $C\ge\max(\{0\}\cup\{c_U\})$. Any parity basis has weight $Cd/2$ minus the reward deleted. The deterministic weighted linear matroid parity algorithm of Iwata and Kobayashi \cite[Corollary 11.2 in the preprint]{IK} applies over the fixed finite field. Clearing denominators uses at most the sum of their binary lengths for the product, and adds only polynomially many bits.
\end{proof}

\subsection{Two primes with one column each}

The only two-prime case with $(b-1)\sum_p r_p(V)\le2$ has $b=2$ and both ranks one. Use one column per window for each prime, zero if needed. This gives two linear matroids on the same menu, possibly over different fields. By \eqref{dualrank} a set of windows may be deleted exactly when it is independent in both duals. Weighted matroid intersection \cite{Frank} maximizes the deleted cost. Each independence test uses elimination in its own field. No identification of the two fields is required.

\subsection{The quaternion exception}

If a Sylow factor is $Q_8\times C_2^j$, its contribution to $R_0$ is $2+j$. Every other nontrivial Sylow factor contributes at least one. Thus the only remaining case in Theorem~\ref{opt}(i) is $G=Q_8$, $b=2$. Here $V$ has rank three, so \eqref{local} alone would not prove tractability.

\begin{proposition}[Contraction at the centre]\label{contract}
For $G=Q_8$ and pair observations, let $F$ be the set of positions with trivial stabilizer and $Z=\{1,-1\}$. If $F=\varnothing$, use the original menu on $Q_8/Z$. Otherwise a minimum certificate consists of a minimum spanning tree on $F$ using available internal pairs and a minimum certificate for the quotient instance obtained by contracting $F$ to one regular $Q_8/Z$ position. If either part is infeasible, no certificate exists.
\end{proposition}
\begin{proof}
Use the target as base point at each position, so a candidate is given by cosets $g_i S_i$. Every nontrivial subgroup of $Q_8$ contains $Z$. Thus if $F$ is empty, the entire action factors through $Q_8/Z$.

Suppose $F$ is nonempty. An internal pair of $F$ agrees with the target precisely when its two group elements are equal. If the chosen internal graph is disconnected, multiply the target values on one component by $-1$. This preserves all selected answers, since $-1$ fixes every position outside $F$. No common translation can make this change while fixing a different regular position. Therefore the internal graph must be connected.

Once connected, all regular elements have a common value $g$. A comparison with a position outside $F$ depends on $g$ only through $gZ$. Replace the entire set $F$ by a single position carrying $gZ$ and replace each external stabilizer by $S_i/Z$. Every quotient solution lifts by taking any lift $g$ of the contracted value and using it everywhere in $F$. Such a lift lies in the target orbit exactly when its quotient is in the quotient target orbit, because the external positions ignore the choice of lift. Internal edges now have no further effect. Nonnegative costs allow a cheapest spanning tree internally and the cheapest representative of each parallel pair externally. For $|F|=1$ the tree is empty.
\end{proof}

The quotient is $C_2^2$, already covered by Lemma~\ref{parity}. Singletons constrain nothing and may always be dropped. Together with Proposition~\ref{coords} this proves Theorem~\ref{opt}(i). Proposition~\ref{gen} and \eqref{span} also give polynomial verification of any proposed certificate, proving membership in $\NP$ for the budget problem at every fixed width.

\section{Unit costs above the threshold}\label{lower}

We use perfect three-dimensional matching \cite{Karp}. Its three parts $X_1,X_2,X_3$ have $k\ge1$ elements each, and $T\subseteq X_1\times X_2\times X_3$ lists the triples. Write $\tau(T)$ for the minimum number of triples covering all elements, with value $+\infty$ if impossible. Then $\tau(T)\le k$ holds precisely when a perfect matching exists.

\subsection{Turning quotient factors into connectivity requirements}

For any $1\le\ell\le R_0(G)$ the abelianization gives a quotient
\[
 G\twoheadrightarrow A_1\times\cdots\times A_\ell,
 \qquad A_j=C_{p_j}.
\]
Indeed one may project onto any $\ell$ coordinates in the product of the elementary quotients $A_p/pA_p$ of \eqref{rank}. The primes may repeat. Give position $v$ an active set $I_v\subseteq[\ell]$ by taking its stabilizer to be the kernel of the projection onto the factors in $I_v$. The value at $v$ is a tuple with one entry in each active factor. Use the all-zero target.

For a selected sublist, form a graph in each layer $j$ on the positions active there. A window adds all edges among its positions active in that layer. Agreement with the zero target means precisely that the values on these positions are equal, independently in each layer. The quotient map is onto, so every independent choice of the common translation in each factor is realized. Consequently,
\begin{equation}\label{connect}
 \text{the sublist certifies the target}
 \quad\Longleftrightarrow\quad
 \text{every nonempty layer is connected}.
\end{equation}
More precisely, let $c_j$ be the number of components in a nonempty layer. Each component can take its own value, and a global translation removes one free choice per layer. Thus the orbit count for these answers is
\begin{equation}\label{productcount}
 \prod_{j\text{ nonempty}}p_j^{\,c_j-1}.
\end{equation}
For any other target, subtract its entries position by position. This commutes with the quotient translations and sends the target to zero, so \eqref{connect} is independent of the target in these instances. All the constructions below include a root $o$ active in every layer.

\subsection{Windows of size at least four}

Use one layer with positions $o$ and the $3k$ elements, all active. For each $e=(x,y,z)\in T$ offer $\{o,x,y,z\}$. If $b>4$, append the same $b-4$ distinct fixed positions of type $G/G$ to each window. They carry no active factors. Criterion \eqref{connect} asks exactly for coverage, giving optimum $\tau(T)$ and budget $k$.

\subsection{Triples and two factors}

Use two layers $A,B$. Introduce $o$ and one position $u_e$ for each triple, active in both. Make element positions $h_x,h_y,w_z$ active only in $A,B,A$, respectively. For each $e=(x,y,z)$ create private positions $a_e,b_e$ active only in $A,B$, respectively. Offer the three windows
\[
 \{u_e,h_x,a_e\},\qquad
 \{u_e,h_y,b_e\},\qquad
 \{o,u_e,w_z\}.
\]
The first two are forced since each private position occurs only once. Before the third windows are selected, layer $A$ has one component for each $x$, containing the $u_e$ incident with $x$, and separate vertices for $o$ and the $w_z$. Layer $B$ has one component for each $y$ and a separate root. Selecting the third window joins the $x$ component and $w_z$ to the root in $A$, and the $y$ component to the root in $B$. Thus the optimum is $2|T|+\tau(T)$ and the budget is $2|T|+k$.

\subsection{Pairs and three factors}\label{pairs}

\lead{Why unit costs need a different argument} Kone\v{c}n\'y et al.\ \cite[Theorem 6 in the preprint]{SMST} use a common root $o$, one vertex $u_e$ per triple and three families of element stars in a reduction to simultaneous minimum spanning trees. The common edges $ou_e$ cost one, while the incidences from $u_e$ to its elements cost zero. In the induced-connectivity problem, simply making these edges all cost one loses the matching test. With no isolated element the optimum would always be $|T|+3k$. Indeed, the union of the three connected layers is connected and has $1+|T|+3k$ vertices. Taking all root edges and one incidence per element attains the resulting lower bound. We keep the common star and force the incidences by using different layers at the two ends of each path.

Use three layers, indexed cyclically by $1,2,3$. The root $o$ and all triple positions $u_e$ are active in all three. The selection edges are $ou_e$, one per triple. For each layer $p$ let $q$ be its successor and $r$ its predecessor in the cycle. For every $x\in X_p$ create a hub $h_{p,x}$ active in $\{p,r\}$ and a position $s_{p,x}$ active only in $r$. Add $h_{p,x}s_{p,x}$ and $s_{p,x}o$. For every incidence $e_p=x$ introduce two private positions $a_{e,p}$ and $b_{e,p}$ active in $\{p,q\}$ and $\{p,q,r\}$, respectively. Add the three edges of the path
\begin{equation}\label{path}
 u_e\;-\;a_{e,p}\;-\;b_{e,p}\;-\;h_{p,x}.
\end{equation}
There are no further edges. Every offered edge costs one.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.13cm,y=.82cm,font=\small,
 pt/.style={circle,draw=deep,fill=white,inner sep=0pt,minimum size=5pt,line width=.8pt},
 force/.style={line width=1pt,deep},opt/.style={dashed,line width=1.15pt,accent}]
 \foreach \i/\id/\act in {0/u_e/pqr,1/a/pq,2/b/pqr,3/h/pr,4/s/r,5/o/pqr}{
   \node at (\i,0.82) {$\id$};
   \node[font=\scriptsize,text=deep] at (\i,0.23) {$\act$};
 }
 \foreach \j/\st in {1/p,2/q,3/r}{\node[anchor=east] at (-.32,-\j) {layer $\st$};}
 \draw[force] (0,-1)--(3,-1);
 \draw[force] (0,-2)--(2,-2);
 \draw[force] (2,-3)--(5,-3);
 \foreach \i in {0,1,2,3,5}{\node[pt] at (\i,-1) {};}
 \foreach \i in {0,1,2,5}{\node[pt] at (\i,-2) {};}
 \foreach \i in {0,2,3,4,5}{\node[pt] at (\i,-3) {};}
 \draw[opt] (0,-3.22)--(0,-3.65)--(5,-3.65)--(5,-3.22);
 \node[fill=white,text=accent,font=\footnotesize] at (2.5,-3.65) {one optional edge in all three layers};
\end{tikzpicture}
\caption{One incidence $e_p=x$. Each column represents one position, with its active layers below its name. Solid segments are required edges for this incidence. In layer $p$ the path joins $u_e$ to $h$. In $q$ it ends at $b$, and in $r$ the branch runs from $b$ to $o$. The same $ou_e$ serves all three incidences of $e$.}\label{fig}
\end{figure}

\lead{Forced edges} In layer $q$, the only neighbor of $b_{e,p}$ is $a_{e,p}$, whose only other neighbor is $u_e$. Hence the first two edges of \eqref{path} are forced. In layer $r$, the only neighbor of $b_{e,p}$ is $h_{p,x}$, forcing the last edge. In that layer $h_{p,x}$ and all its adjacent private $b$ vertices have only the route through $s_{p,x}$ to the root. Both edges of that route are forced, even if there are no incidences at $x$. There are therefore
\begin{equation}\label{forced}
 F_0=9|T|+6k
\end{equation}
forced edges of the displayed types.

\lead{What remains in one layer} Fix $p$ and temporarily omit every $ou_e$. The paths for elements of $X_p$ form disjoint subdivided stars centred at $h_{p,x}$, one per $x$, since each $u_e$ belongs to exactly one such star. A missing element gives a singleton star. For the incidences of the other two parts, the second and third rows of Figure~\ref{fig} describe all contributions. One part adds only pendant paths at $u_e$. The other adds trees at $o$, with one branch through each corresponding $s$ and $h$. No two stars are joined. Thus this layer is a forest, and adding $ou_e$ joins exactly the star for $e_p$ to the root component. The three layers become connected precisely when the selected triples cover all elements. The optimum is $F_0+\tau(T)$ and the budget is $F_0+k$.

Each construction has polynomial size. The required numbers of factors for $b=2$, $b=3$ and $b\ge4$ are respectively $3$, $2$ and $1$. Each is available when $(b-1)R_0(G)\ge3$.

\begin{center}
\small
\begin{tabular}{@{}cccl@{}}
\toprule
Window size & Factors used & Forced cost & Optimum\\
\midrule
$2$ & $3$ & $9|T|+6k$ & $9|T|+6k+\tau(T)$\\
$3$ & $2$ & $2|T|$ & $2|T|+\tau(T)$\\
$b\ge4$ & $1$ & $0$ & $\tau(T)$\\
\bottomrule
\end{tabular}
\end{center}
\noindent Here the forced cost counts the designated auxiliary windows only. In every row the budget adds $k$ to that cost. The formula remains valid when some element is isolated, with $\tau(T)=+\infty$.

\lead{Hardness with a sufficient menu} We may restrict three-dimensional matching to instances in which every element occurs. Replace any instance with a missing element by the fixed no-instance on three copies of $\{0,1\}$ with triples $000,011,101$. Every element occurs, but no two triples are complementary. In each construction, taking every window now connects every layer. By \eqref{connect} the full menu certifies every target, yet budget feasibility still decides perfect matching. All the stabilizers contain $[G,G]$. Conversely this containment is easy to test, and for such types universality of the full menu is tested on any single target by independent translations. Thus the stated restriction itself is polynomially recognizable. This proves Theorem~\ref{opt}(ii).

\Needspace{12\baselineskip}
\subsection{How many induced subgraphs can share an edge?}

Let $B=(V_B,E_B)$ be a finite simple graph and $S_1,\ldots,S_a$ a list of nonempty subsets of $V_B$. Choose $J\subseteq E_B$ of minimum total cost such that $(V_B,J)[S_i]$ is connected for every $i$. Each selected edge is paid for once. Define the multiplicity of $e$ to be the number of $S_i$ containing both endpoints.

\begin{theorem}[Edge multiplicity]\label{threegraphs}
If every edge has multiplicity at most two, optimization is polynomial for any number of sets and nonnegative rational costs. At multiplicity at most three, unit-cost budget decision is $\NP$-complete even for three sets with the following simultaneous restrictions.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item The host graph is bipartite and each induced host graph is connected.
\item The edges of multiplicity three form a star. Its centre belongs to all three sets and its deletion leaves a forest in each induced host graph.
\item Every remaining edge has multiplicity two.
\end{enumerate}
\end{theorem}
\begin{proof}
First reject if any $B[S_i]$ is disconnected. Take a direct sum over $\F_2$ of the vertex-edge incidence matrices of the induced graphs, with disjoint row blocks. In each block the rank on any edge subset is $|S_i|$ minus its component count, since a spanning forest gives independent columns and every remaining edge is the sum of the columns on its forest path. A host edge thus supplies a group of columns, one in each block where it occurs. The retained columns have full original rank precisely when all required subgraphs are connected. If every group has size at most two, pad with zeros and apply the dual construction and Lemma~\ref{parity}. An edge of multiplicity zero is harmless.

For hardness use Section~\ref{pairs} with no missing elements. In Figure~\ref{fig} the path edges from $u_e$ to $h$ each have multiplicity two. The only edges of multiplicity three are $ou_e$. To enforce (iii), replace each two-edge link $h$--$s$--$o$ by a private four-edge path
\[
 h\;-\;c\;-\;s\;-\;t\;-\;o,\qquad
 I_c=\{p,q,r\},\qquad I_s=I_t=\{q,r\},
\]
as shown in Figure~\ref{figlink}, keeping $I_h=\{p,r\}$. Each edge of this path occurs in exactly two layers. In $r$ this is the unique route from $h$ and its adjacent $b$ vertices to the root, forcing all four edges. In $p$ it adds just the leaf $c$ at $h$, and in $q$ it adds a pendant path $o$--$t$--$s$--$c$. Neither addition joins different element components. Consequently the three coverage tests are unchanged and the forced cost increases by $2$ per element to $9|T|+12k$. Use budget $9|T|+13k$.

One bipartition class consists of $o$, the $h$ vertices, the $a$ vertices and the new $s$ vertices. All other vertices are in the opposite class. Deleting $o$ removes the entire selection star and leaves subgraphs of the three forests established above, with at most pendant paths added. The full induced graphs are connected by coverage. Testing the selected edges for connectivity proves membership in $\NP$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.08cm,y=.69cm,font=\small,
 pt/.style={circle,draw=deep,fill=white,inner sep=0pt,minimum size=5pt,line width=.8pt},
 force/.style={line width=1pt,deep}]
 \foreach \i/\id/\act in {0/h/pr,1/c/pqr,2/s/qr,3/t/qr,4/o/pqr}{
   \node at (\i,.97) {$\id$};
   \node[font=\scriptsize,text=deep] at (\i,.24) {$\act$};
 }
 \foreach \j/\st in {1/p,2/q,3/r}{\node[anchor=east] at (-.32,-\j) {layer $\st$};}
 \draw[force] (0,-1)--(1,-1);
 \draw[force] (1,-2)--(4,-2);
 \draw[force] (0,-3)--(4,-3);
 \foreach \i in {0,1,4}{\node[pt] at (\i,-1) {};}
 \foreach \i in {1,2,3,4}{\node[pt] at (\i,-2) {};}
 \foreach \i in {0,1,2,3,4}{\node[pt] at (\i,-3) {};}
\end{tikzpicture}
\caption{Replacement of the link from $h$ to $o$ in Figure~\ref{fig}. Each column is one vertex. The first edge is shared by $p,r$ and each remaining edge by $q,r$. Only $r$ contains the entire path.}\label{figlink}
\end{figure}

The positive result allows arbitrarily many sets. For two sets it also follows by weighted intersection on two dual graphic matroids, as in the two-color construction of Hurtado et al.\ \cite{Hurtado}. The hard instances use a restricted host. If every pair is available at unit cost, the constant-number-of-sets algorithm of Chen et al.\ \cite{Chen} applies. Three-color hardness for Euclidean edge lengths \cite{ALT} concerns a different cost model.

\clearpage
\section{Finite checks and reproducibility}\label{checks}

The source includes a deterministic program using only the Python standard library. The extraction command follows the document terminator. Use Python 3.9 or later with assertions enabled. These tests exercise finite instances of the reductions. The polynomial bounds rely on the proofs and cited algorithms.

\begin{center}
\small
\renewcommand{\arraystretch}{1.10}
\begin{tabular}{@{}p{.29\linewidth}p{.675\linewidth}@{}}
\toprule
Check & Instances and comparison\\
\midrule
Coordinates &
All subgroups and all left translates in six examples, including a central quotient of $C_9\rtimes C_9$ and $Q_8\times C_2$. Both additivity identities are tested on every triple.\\[3pt]
Orbit counts &
Direct enumeration against \eqref{burn} for 1,014 records on the nine-point action, including 908 inconsistent ones. The same action tests 432 target and sublist choices in \eqref{index} and \eqref{span}.\\[3pt]
Hardness and fixed counts &
All 205 connected labelled graphs with two fixed shores of size three test \eqref{shore} and the degree reduction. Formula \eqref{tri} is checked on 535 records for the symmetries of a square.\\[3pt]
Four-point actions &
For $m=2,3,4,5$, the program checks 878 ordered type lists of length below $m$, covering 172,952 tuples in 9,056 affine orbits. The all-zero answer at each full width gives the eight-cycle upon identifying left vertices with equal neighborhoods.\\[3pt]
Weighted deletion &
All binary matrices with two rows and six columns grouped into three pairs, with costs $0,1/3,7/4$. Also 1,456 deletion tests for two one-row matrices over $\F_2$ and $\F_3$.\\[3pt]
Quaternion contraction &
All 33,864 pair subsets across four profiles with zero to three regular positions and three external stabilizers $Z,\langle i\rangle,\langle j\rangle$.\\[3pt]
Matching reductions &
All 256 triple families on parts of size two, with every selection at widths $2,3,4$ and in the modified pair construction of Figure~\ref{figlink}. The bipartition, forest and multiplicity conditions are checked directly.\\[3pt]
Edge multiplicity &
For 147 three-set families on four vertices, the direct sum rank test agrees with induced connectivity on 9,216 subgraphs.\\
\bottomrule
\end{tabular}
\end{center}

In the matching tests, 175 families have a perfect matching, 18 admit a cover but no perfect matching, and 63 have an isolated element. Each of the four constructions gives $3^8=6{,}561$ combinations of a family and a selected subfamily. Indeed, each possible triple can be absent, available but omitted, or selected. For each designated forced window we also delete that window alone from the full feasible menu. By monotonicity this suffices to establish its necessity in the tested instance.

The examples also distinguish the two uses of a tuple in the results. A compatible tuple supplied with a hard counting instance guarantees existence. A tuple supplied for certification fixes the orbit to be distinguished and thereby determines the stabilizers in \eqref{origin}.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\end{document}